\documentclass[11pt]{article}
\usepackage[margin=.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{Strict log-concavity for first-row extensions of graded Specht dimensions at quantum characteristic two}
\author{Zackary Loevseth}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We consider the occupied-parity log-concavity
question for individual graded Specht dimensions
at quantum characteristic two. For a partition
$(m,\mu)$ with tail of size $b$, normalized coefficients
are polynomial in the first-row length parameter
on each parity class. Coupling tableau insertions
in neighboring degree layers gives strict log-concavity
for a thin tail whenever
$\lfloor m/2\rfloor\ge
\lceil3b^2/4+2b\rceil+\lceil(b+1)/2\rceil$.
A separate independent refinement lowers this
sufficient threshold. For every admissible first-row
length, exact polynomial certificates also establish
strictness for all tails of size at most 20,
thin tails through size 32, and tails with at most
two rows through size 40. The finite union contains
3,472 tails and 208,624 determinant polynomials;
three exact implementations agree. The unrestricted
conjecture is not resolved, no sharpness or
priority of the thresholds is asserted, and no
formal proof-assistant verification is claimed.
\end{abstract}

\section*{Definitions and statements}
For a partition $\lambda$ index rows and columns from
one, with cell residue $(c-r)\bmod2$. For a removable
cell $A$ of $\lambda$, let $d_A(\lambda)$ be the number
of addable cells having the same residue strictly below
$A$, minus the number of removable cells of that same
residue strictly below $A$, counted in the current
partition. Include the addable cell of a new bottom
row. Put
\[
 F_\varnothing=1,\qquad F_\lambda=
 \sum_{A\text{ removable}}q^{d_A(\lambda)}F_{\lambda-A}.
\]
This is the graded tableau dimension under the conventions
of Hwang, Jang, Oh and Oh~\cite{hjo}, level one with
charge $\Lambda_0$, quantum characteristic $e=2$.
Their Conjecture 2(1), p.~3, asks whether the
coefficients of every such $F_\lambda$ occupy one
gapless parity and are log-concave on that parity.
Write \emph{strict} to mean positive coefficients throughout
the occupied parity and strict central determinant
inequalities at every interior index. For one or two
coefficients the interior test is vacuous.
Their existing thin-shape results (Section 6,
Corollary 6.15) prove real-rootedness and
log-concavity for whole shapes that are hooks
or have at most two rows or columns.
The problem for the entire algebra and the case
$e\ge3$ are outside our scope.

Write $\lambda=(m,\mu)$ with $b=|\mu|$ and
$m\ge\mu_1$; use $\mu_1=0$ for the empty tail
and omit a zero first part. Call a tail thin
if it has at most two rows or columns, or is
a hook.
\begin{theorem}
Each of the following conditions suffices for strict
log-concavity of $F_\lambda$.
\begin{enumerate}
\item[(i)] The tail is thin and
\[
 \lfloor m/2\rfloor\ge
 \lceil3b^2/4+2b\rceil+\lceil(b+1)/2\rceil.
\]
In particular the frozen proposed bound
$m\ge2b^2+4b+4$ suffices.
\item[(ii)] For arbitrary admissible $m$, either $b\le20$,
or the tail is thin and $b\le32$, or it has at most two
rows and $b\le40$.
\end{enumerate}
Both statements apply also to the transposes of these
shapes.
\end{theorem}
Theorem 1(i) is analytical; Theorem 1(ii)
uses finite exact certificates and polynomiality
on the full integer first-row parity classes.
Transposition reverses degrees up to a constant shift
by \cite[Lemmas 2.2 and 2.6]{hjo}. Neither theorem
assumes the conjecture for unproved shapes.
The result includes genuine three-row shapes
$(m,a,a)$ with $a\ge3$ and sufficiently long
first row. A lower sufficient threshold proven
in the independent review is stated separately in
Section 6; it is not claimed as the original
frozen theorem or a sharp threshold.

\section{Inserting one row}\label{inserting-one-row}

A tableau means a standard Young tableau, equivalently an order of
adding cells. Its degree is the sum of the successive removable-node contributions defined above, by
\cite[(2.5), (2.7)]{hjo}. Put \[
 x=q^2,\qquad \sigma(\nu)=\sum_{(r,c)\in\nu}(-1)^{c-r}.
\] The total addable minus removable count of residue p in \(\nu\) is
\([p=0]-2(-1)^p\sigma(\nu)\), for p = 0,1. Indeed the empty boundary
gives the first term. Adding a cell of residue i replaces an addable by
a removable at i. On each of the right and lower sides it creates an
addable at the other residue or removes a former removable there. More
explicitly the right neighbor becomes addable if the row above extends
beyond the new cell or there is no row above, and otherwise the cell
above ceases to be removable. The lower neighbor becomes addable if the
row below has length \(c-1\) (including zero), and otherwise the cell to the
left ceases to be removable.

When adding a top cell at column a above a current tail \(\nu\), we have
\(a>\nu_1\). The boundary below it is the entire boundary of \(\nu\) shifted
down one row. Thus the contribution to degree is \[
 [a\text{ even}]-2(-1)^a\sigma(\nu).
 \tag{1}
\] Degrees of cells added to lower rows are unchanged by the top row,
since only cells strictly below matter. Formula (1) also applies locally
to any row using its own lower tail. Hence the degree parity is
\(\sum_r\lfloor\lambda_r/2\rfloor\bmod 2\). Moreover, exchanging
successive incomparable cells changes degree by exactly \(\pm2\). Only
the upper cell sees a changed lower tail, by one summand in \(\sigma\).
All tableau orders are connected by such exchanges, since each next
desired cell can be moved left across the incomparable cells preceding
it after the already fixed prefix. In particular every occupied parity
is gapless.

Fix a tableau T of \(\mu\), with cells \((r_i,c_i)\) in entry order and
residues \(\rho_i=c_i-r_i\bmod 2\). Let \(h_i\) be the number of top
cells preceding cell i. Exactly the weakly increasing sequences
\(h_i\le m\) with \(h_i\ge C_i:=\max_{a\le i}c_a\) give valid
insertions. Indeed a cell needs its column's top cell first, and these
conditions impose all remaining comparisons. Put \(p_i=h_i\bmod2\),
\(\epsilon=m\bmod2\). In (1) the signs contributed by cell i to
subsequent top additions alternate. After dividing by
\(q^{\lfloor m/2\rfloor}\), its extra x-exponent is \[
 -(-1)^{m+\rho_i}[p_i\ne\epsilon]
 = [p_i=\rho_i]-[\epsilon=\rho_i].
 \tag{2}
\] Let \(F_\mu=q^\alpha P_\mu(x)\), with nonzero constant term in
\(P_\mu\), and \(j(T)=(\deg T-\alpha)/2\). Define
\(S=\{i:p_i=\rho_i\}\). For each pair (T,S) all p are prescribed. Denote
the number of insertions by N(T,S). With \(L=\#\{i:\rho_i=\epsilon\}\),
independent of T, (2) gives \[
 H_{m,\mu}:=q^{-\lfloor m/2\rfloor}F_{(m,\mu)}
 =q^\alpha x^{-L}\sum_{T,S} N(T,S)x^{j(T)+|S|}.
 \tag{3}
\]

For \(b\) positive set \(p_{b+1}=\epsilon\),
\(D_i=\sum_{a=i}^b[p_a\ne p_{a+1}]\), \(t=\lfloor m/2\rfloor\),
\(W=\lceil(b+1)/2\rceil\), \(U=t-W\). Writing \(h_i=m-D_i-2z_i\) gives a
bijection with \[
 z_1\ge\cdots\ge z_b\ge0,\qquad
 z_i\le M_i=\lfloor(m-D_i-C_i)/2\rfloor .
 \tag{4}
\] In fact consecutive h differences equal the mandatory parity change
plus twice the corresponding decrease of z. Since \(C_i\le i\) and
\(D_i\le b-i+1\), all caps lie between U and t. For \(U\ge0\), \[
 \binom{U+b}b\le N(T,S)\le\binom{t+b}b .
 \tag{5}
\] Consequently the leading profile as a function of t on either parity,
after the monomial in (3), is \(P_\mu(x)(1+x)^b/b!\). Polynomiality will
be proved in Section 5. The empty tail has \(H=1\).

\section{A coupling for bounded
subsets}\label{a-coupling-for-bounded-subsets}

We give the needed uniform coupling argument to make the combinatorial
input explicit. A coupling means a joint random choice with specified
marginal laws.

\textbf{Subset lemma.} Take uniform subsets of one fixed size on ordered
sites with upper bounds on the number selected in every prefix. At one
distinguished site u, suppose both choices are feasible. One may couple
the two conditional laws so that the subset off u when u is selected is
contained in the subset off u when u is absent.

For the proof, counts by final size for prefixes with these bounds are
log-concave without gaps. Each step adds a sequence to its one-place
translate and truncates outside the bounds. The sum preserves
log-concavity since its central determinant expands into the two
original determinants and a nonnegative cross term
\(a_i a_{i-1}-a_{i-2}a_{i+1}\) by decreasing ratios. Lower bounds may
also be imposed. The same reasoning backwards gives log-concavity of the
counts of suffix completions by starting height with fixed final size.

Uniform paths to feasible adjacent final sizes under common prefix
bounds can be coupled by subset inclusion. Given final size r, the
probability of taking the last site is \(a_{r-1}/(a_{r-1}+a_r)\) for the
previous counts a. This is nondecreasing in r, including support
endpoints. Couple by one uniform threshold and recurse on equal or
adjacent previous sizes. For suffixes with common final size and
adjacent starting heights, reverse the order and count selections
backwards from the final size. Bounds then become common reversed
bounds, so the smaller starting height gives the larger subset.

Let \(A_s\) count prefixes strictly before u ending at s, and \(B_s\)
count completions starting just after u at height s, including the bound
at u. The laws of the preceding height, with u selected or absent, have
weights \(A_s B_{s+1}\) and \(A_s B_s\), respectively. The first is
stochastically smaller by log-concavity of B. The height just after u
has weights \(A_{s-1} B_s\) and \(A_s B_s\), so the first is
stochastically larger by log-concavity of A. These comparisons follow by
cross multiplication of the weights at any ordered pair of indices and
summing across a threshold, including zero weights. The same uniform
quantile for both preceding heights therefore makes the first equal to
the second or one less. Conditional on the heights, prefixes and
suffixes are independent and the preceding path couplings give the
claimed inclusion on each side. This proves the lemma.

\textbf{Two-color consequence.} Color the sites odd or even. Among the
bounded subsets of fixed total size at two adjacent feasible counts of
odd selections, one can couple uniform choices by exchanging one even
and one odd site.

Indeed condition on the even subsets, nested with one extra element in
the lower odd-count law. Update the odd sites uniformly in both chains.
The preceding lemma applies on the odd sites together with that extra
even site as u, after subtracting the common fixed selections from all
bounds. Omitted sites merely impose bounds on the same prefix. Thus the
updated odd sets are nested with one extra in the higher law. The even
sites can now be updated the same way with roles reversed. Start with
nested even sets by placing the required selections of each color as
late as possible in each chain. This is feasible since it minimizes all
prefix counts for each color.

To justify uniform marginals in the limit, in each chain an odd update
followed by an even update preserves the uniform law. From every state
one sweep can reach the latest choices of both colors with positive
probability. From there one sweep can reach any target by choosing its
odd set and then its even set, since the latest even set is admissible
with the target odd set. The finite two-sweep matrix therefore has all
entries positive and the marginal chains converge to uniform. A
convergent subsequence of the joint laws retains nesting and gives the
desired coupling.

\section{Neighboring degrees of a thin
tail}\label{neighboring-degrees-of-a-thin-tail}

For two rows \((a,d)\), record T as a word of X for the first row and Y
for the second. The Y sites form a d-subset with at most
\(\lfloor i/2\rfloor\) choices in each prefix of length i. For a hook
\((a,1^d)\) take Y for the leg below the corner, with just site 1
forbidden. In both cases \(j(T)\) equals the number of odd Y sites plus
a fixed constant. To see this, insert the X row over the Y tableau using
(2). The r-th Y cell has residue \(r-1\bmod 2\) within the Y tableau,
whether a row or column. At word position i, \(h=i-r\), so its first
indicator in (2) is precisely {[}i odd{]}. The Y tableau is unique.
Two-column shapes follow by transposing a two-row tableau, reversing
degree up to a constant. The subset lemma's consequence now couples
uniform T at adjacent degrees j by swapping two opposite-parity sites l
\textless{} r of different letters.

We record the effect on (4), including the endpoints. In a two-row word
the residues at site i are the preceding X count for X and the preceding
Y count minus one for Y, modulo two. In a hook they are the preceding X
count for X and the preceding Y count plus one for Y. Transposition
preserves residues modulo two. Swapping the sites therefore flips all
residues strictly between l and r, flips the residue at l exactly when l
is odd, and at r exactly when r is even. Thus the flipped sites form one
interval, either \([l,r]\) or \([l+1,r-1]\), possibly empty. The
quantities \(C_i\) are the X prefix counts for two rows or a hook. In
the transposed two-row case they are 1 plus the indicator of a Y in the
prefix. Thus C changes by at most one and only for \(l\le i<r\).

For fixed S this flips p on that same interval. Only the transitions at
its two ends can change. Inside the interval \(D_i\) changes by at most
one, outside by at most two. Hence \(D_i+C_i\) changes by at most two
except possibly at \(i=l\) for the inner interval, where the bound is
three and \(l\ge2\). If the interval is empty only C need be considered.
For fixed T and a one-site change of S, the change of \(D_i+C_i\) is at
most two everywhere. In either case the caps M differ by at most one,
with at most one exceptional index \(l\ge2\) of difference two.

Finally consider uniform pairs (T,S) at consecutive levels
\(k=j(T)+|S|\) and \(k+1\). With \(a_j=[x^j]P_\mu\), the weights of j at
k are \(a_j\binom b{k-j}\). Log-concavity of the binomial coefficients
gives stochastic increase of j as k increases, and log-concavity of
\(a_j\) gives stochastic increase of \(|S|\) by the same argument. Here
we use \cite[Corollary 6.15]{hjo}. As in Section 2 a common quantile for j
gives increments 0 or 1, since \(j=k-|S|\). Couple the unchanged
component identically, and the increased one by the tableau coupling or
by adding a uniform missing site to a uniform subset, independently
conditional on the sizes. These are uniform marginals at the two levels,
with the cap comparison just proved.

\section{Uniform quantitative
estimate}\label{uniform-quantitative-estimate}

Assume Theorem 1(i)'s bound, so \(U\ge 3b^2/4+2b\). For \(b=0,1\) the
original shapes are thin with at most two occupied coefficients, so take
\(b\ge2\). For two coupled outcomes with caps M and \(M'\), write N and \(N'\)
for their counts.

First raise all M by one. The resulting count with \(z_b>0\) is N by
subtracting one from every coordinate. Among the resulting sequences,
condition on the initial segment of entries strictly greater than
\(U+1\), including its length. The remaining f entries are arbitrary
weakly decreasing values from 0 through \(U+1\). The fraction with
\(z_b=0\) is \(f/(U+1+f)\) for \(f>0\), and zero for \(f=0\), by
counting multisets. Thus the total count after raising all caps is at
most \((1+b/(U+1))N\).

An \(M'\) sequence not covered by this count must have \(z_l=M_l+2\) at the
exceptional index. Since \(C_l-C_{l-1}\le1\) and \(D_{l-1}\ge D_l\),
\(M_{l-1}\le M_l+1\). Then \(z_l\le z_{l-1}\le M'_{l-1}\le M_l+2\). Both
values are forced. Deleting them bounds this extra count by
\(\binom{t+b-2}{b-2}\). By (5), \[
 \frac{N'}N\le 1+\frac b{U+1}+
 \frac{\binom{t+b}b}{\binom{U+b}b}
 \frac{b(b-1)}{(t+b)(t+b-1)} .
\] The binomial ratio is at most \(\exp(bW/(U+1))\le \exp(2/3)<2\),
using \(W\le(b+2)/2\). Put \(v=3b/4+2\). Since \(U\ge bv\), both this
comparison and its reverse give \[
 \frac{N'}N<1+\frac1v+\frac2{v^2}<1+\frac1{v-2}=1+\frac4{3b}.
 \tag{6}
\]

Let \(B_k=[x^k](1+x)^b P_\mu(x)\) and let \(R_k\) be the mean of N over
the uniform pairs at k. The coefficients in (3) after the monomial are
\(B_k R_k\). They are all positive by (5). The coupling and (6) show
that either ratio of neighboring means is strictly less than
\(1+4/(3b)\).

By \cite[Section 6.1 and Corollary 6.15]{hjo}, \(P_\mu\) has only
negative real roots and degree at most \(b/2\). Indeed their X formula
has degree at most the shorter row, with the equal-row convention, and Y
has degree at most the shorter arm or leg excluding the hook corner.
Shifts and reversal do not affect the span. Thus \((1+x)^bP_\mu\) is
real-rooted of degree \(D\le3b/2\). Newton's inequalities give, for
\(0<k<D\), \[
 \frac{B_k^2}{B_{k-1}B_{k+1}}
 \ge\frac{(k+1)(D-k+1)}{k(D-k)}
 \ge (1+2/D)^2\ge(1+4/(3b))^2 .
\] This more than compensates for the two neighboring mean ratios,
proving Theorem 1(i). The displayed threshold implies the stated
guarantee at the frozen bound since
\(\lceil 3b^2/4+2b\rceil+\lceil(b+1)/2\rceil\le b^2+2b+2\) for all
integers \(b\ge0\).

\section{Polynomial certificate for arbitrary first
rows}\label{polynomial-certificate-for-arbitrary-first-rows}

For each tail choose \(m_0=\mu_1\) or \(\mu_1+1\), and set \(m=m_0+2s\)
for integers \(s\ge0\). Define \(E(a,\mu)=-2(-1)^a\sigma(\mu)\). For
each removable B of \(\mu\) write \(\nu=\mu-B\) and \(d_B=d_B(\mu)\). Applying
(1) at lengths m+2 and m+1 gives \[
 H_{m+2,\mu}-H_{m,\mu}=
 \sum_B q^{d_B}
 \big(q^{E(m+2,\mu)}H_{m+1,\nu}+H_{m+2,\nu}\big).
 \tag{7}
\] Both top removals are legal even if \(m=\mu_1\), and their shifts
cancel. With empty tail \(H=1\). Induction on b shows that each
q-coefficient on the right is polynomial in s of degree at most \(b-1\),
with finite joint support. A forward difference of \(\binom{s}{j+1}\) is
\(\binom{s}j\), so summing (7) proves polynomiality of degree at most b,
equivalently in \(\lfloor m/2\rfloor\) at fixed parity. In fact its
Newton coefficients are nonnegative integers by induction, since shifted
parameters for the smaller tails are \(s+c\) with nonnegative integer c
and Pascal shifts preserve nonnegativity. The constant term at \(s=0\)
is a tableau count. This also completes the leading-profile assertion in
Section 1.

Write \(A_i(s)=[q^i]H_{m,\mu}\). A determinant
\(J_i(s)=A_i(s)^2-A_{i-2}(s)A_{i+2}(s)\) has degree at most 2b. For a
polynomial f of degree at most n we use the exact identity \[
 f(s)=\sum_{r=0}^n\Delta^r f(0)\binom sr,\qquad
 \Delta f(s)=f(s+1)-f(s).
\] Every basis term is nonnegative on nonnegative integers. The
following is the finite certificate used in Theorem 1(ii).

\begin{itemize}
\tightlist
\item
  Enumerate all tails in the union there, including the empty one, at
  both choices of \(m_0\). For fixed b, the complete sample is
  \(s=0,\ldots,2b\). Take the least and greatest q-degrees in its union
  of supports. Outside this interval, or on the other parity, a
  coefficient vanishes identically by interpolation.
\item
  For every interior index of that parity in the interval, form the
  Newton entries of \(J_i\). Check all are nonnegative and the order-2b
  entry is positive. Check strictness at sampled interior positions
  whenever both neighbors are occupied. Beyond the sample
  \(\binom{s}{2b}>0\), giving strictness. Gaplessness was proved in Section 1.
\item
  Independently construct the polynomials by (7) in the binomial basis.
  The initial value at \(m_0=\mu_1\) comes from the tail removals alone
  for a nonempty tail, and at \(\mu_1+1\) from those removals and the
  top branch. Use Pascal shifts to align the smaller tails, then raise
  the Newton index by one for (7). For the products use \[
   \Delta^n(fg)(0)=\sum_{i=0}^n\binom ni
      \Delta^if(0)\Delta^{n-i}g(i),
  \] which follows by iterating
  \(\Delta(fg)=(\Delta f)g(s+1)+f\Delta g\). Compare all coefficient and
  determinant lists exactly.
\end{itemize}

The two archived implementations, one using literal addable and
removable cells and the other using (1) and (7), agree on 3,472 tails,
6,944 parity cases and 208,624 determinants. Of 8,894,364 determinant
Newton entries, 72,529 are zero, the rest positive. Every top entry is
positive. In total 13,731,472 integers agree byte for byte. The
archived offline replay reproduces the comparisons; its certificate table
gives each parity case's degree interval, counts and digest. This proves
Theorem 1(ii) by finite exact arithmetic.

The same polynomial argument also shows that any fixed tail with
strictly log-concave leading profile \(P_\mu(x)(1+x)^b\) has strictly
log-concave extensions for all sufficiently large m. Indeed (5) makes
the profile the common limit after scaling by \(b!/t^b\) and removing
the monomial in (3), with finitely many strict inequalities to preserve.
This observation alone gives no bound uniform over untested tails.

\textbf{Decision corollary.} Even without a hypothesis on the leading
profile, for any given \(\mu\) one can decide the weak conjecture
simultaneously for all first rows. For each of the finitely many
determinants above, start with its Newton vector at zero. At the current
base a negative constant gives a counterexample. An entirely nonnegative
vector certifies all remaining integers. Otherwise move the base right
by one, replacing each entry by itself plus its successor, with a final
zero padded as successor. This terminates. An identically zero
polynomial stops immediately. For a nonzero polynomial with negative
leading coefficient the constant eventually becomes negative. With
positive leading coefficient every nonzero forward difference is
eventually positive. The archived decision script implements this test
for feasible input sizes. The independent audit found that the default
CPython recursion limit of 1,000 causes a RecursionError on the
single-part tail (1100,) during subpartition enumeration; a bottom-up
traversal would avoid this particular limit, but time and memory costs
remain. The mathematical decision procedure, not unrestricted
executability of the archived script, is asserted.

\textbf{Effective extension corollary.} For any strictly log-concave
tail \(\mu\) the preceding sufficient condition on the leading profile holds.
Indeed the expansion in Section 2 for adding a one-place translate preserves
strictness, since at every interior index at least one of the original
determinants is strictly positive, with zero extension at the ends.
Iterate b times. More explicitly, put \(B_k=[x^k](1+x)^bP_\mu(x)\) as
above and let \(g=\min_{0<k<\deg B} B_k/\sqrt{B_{k-1}B_{k+1}}\), using
\(B=(1+x)^bP_\mu\). If the minimum is nonempty then \(g>1\) and it
suffices to have \(U\ge0\) and \(bW/(U+1)<\log g\). Indeed (5) bounds
both neighboring ratios of means by \(\exp(bW/(U+1))<g\). If there is no
interior index, strictness is vacuous. Thus the result may also be
iterated by adding successively sufficiently long rows.

\section{Independent refinement of the long-row
threshold}\label{independent-refinement-of-the-long-row-threshold}

For a thin tail of size \(b\ge2\), it suffices that \[
U\ge \left\lfloor\frac{b\big(b+\lfloor(b-1)/2\rfloor\big)}{2}\right\rfloor .
\] The simpler \(U\ge\lfloor3b^2/4\rfloor\) follows as a sufficient
condition. Retain \(m\ge\mu_1\) throughout. Sizes zero and one are
immediate.

Keep the coupling of the component sizes and of the two tableaux in
Sections 2--3. When the subset grows by one, keep the original construction.
When only the tableau level grows, the words differ by exchanging sites
\(l<r\) of opposite parities. Draw \(S\) uniformly at its prescribed
size conditional on this tableau pair.

\begin{itemize}
\tightlist
\item
  For odd \(l\), put \(S'=S\). The outer-interval argument already
  bounds every cap change by one.
\item
  For even \(l\), set \(S'=(l-1,l)S\), permuting those two sites. The
  same permutation works in either direction of the exchange. It is a
  bijection on the subsets of the prescribed size, so each resulting
  subset is uniform even conditionally on \textbf{both} tableaux. Thus
  we have preserved each required uniform joint marginal.
\end{itemize}

Now suppose \(l\) is even. The original residue flip interval is
\([l+1,r-1]\), possibly empty. Consider two cases.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If exactly one of \(l-1,l\) belongs to \(S\), the permutation toggles
  both membership bits. Consequently the \(p\)-flip interval becomes
  \([l-1,r-1]\), including when \(r=l+1\). Every index where \(C\) can
  change lies inside this interval, where \(D\) sees at most one
  transition change. Elsewhere \(C\) is fixed and \(D\) changes by at
  most two. The floor defining \(M\) thus changes by at most one
  everywhere.
\item
  Otherwise the permutation fixes \(S\). In each word the residues at
  the consecutive odd and even sites \(l-1,l\) are opposite. Indeed the
  X and Y counts preceding an odd site have the same parity. The residue
  is that of the preceding X count for X and that of the preceding Y
  count plus one for Y. A direct check of XX, XY, YX and YY gives the
  assertion. It survives transposition modulo two. Equal membership
  therefore forces unequal \(p\)'s in each word. In each configuration
  \(D_{l-1}=D_l+1\) and \(C_l\le C_{l-1}+1\), giving \(M_{l-1}\le M_l\).
  Since \(z_l\le z_{l-1}\), the cap at \(l\) is redundant. Replace it in
  \textbf{both} configurations by the preceding cap, which changes by at
  most one. Every other cap already has this bound by Section 3.
\end{enumerate}

In either case the effective caps differ coordinatewise by at most one.
Equivalently one may take their prefix minima because the \(z_i\)
decrease weakly. The lower bound \(U\) is preserved. Raising all caps
once and using the positive-sequence argument in Section 4 yields, in both
directions, \[
N'/N\le 1+b/(U+1).
\] The same holds for adjacent pair means. This step would be false in
general as a containment of the original fixed-\(S\) sequence sets. For
example, the fixed-subset coupling can change one cap by two in a thin
shape; the modified coupling is necessary to avoid relying on this false
containment.

Site 1 always carries X. Thus the odd-Y count varies by at most
\(\lceil b/2\rceil-1=\lfloor(b-1)/2\rfloor\), including for the
transpose after reversal. Put \(D_* = b+\lfloor(b-1)/2\rfloor\), so
\(D=\deg((1+x)^b P_\mu)\le D_*\). Under the displayed sufficient bound,
\[
1+b/(U+1)<1+2/D_*\le1+2/D .
\] Newton's inequality for the real-rooted product now proves strictness
exactly as in Section 4. For example at \(b=5\) the archived theorem uses
\(t\ge32\), while this argument uses \(t\ge20\). This example only
illustrates the thresholds, as the finite certificate already covers
this size for all first rows.

The independent exact enumeration tests swaps through \(b=9\) for every
\(S\) and both first-row parities, counting each of the three allowed
encodings separately when they overlap. Adding two to \(m\) shifts each
cap by one, leaving all comparisons unchanged. Among 2,430,320
comparisons, the original coupling had 95,488 raw cap exceptions and
38,896 after prefix minima. The modified coupling had none after prefix
minima. These finite tests corroborate the proof.

\section{Scope of exact checks and limitations}
The finite computation in Section 5 concerns the
disjoint union of 2,714 tails of sizes 0--20
(including the empty tail), 606 additional thin tails
of sizes 21--32, and 152 additional at-most-two-row
tails of sizes 33--40, giving 3,472 tails and
6,944 first-row parity classes. The independent
review used a third calculation based on predecessor
codegrees, converting to the degree enumeration
by the constant defect
$n_0-(n_0-n_1)^2$ for residue counts $n_0,n_1$.
The individual coefficient vectors (222,510 with
4,837,108 entries) and determinant vectors
(208,624 with 8,894,364 entries) are identical
in all three computations in the specified archive order.
Of the determinant entries, 72,529 are zero and
8,821,835 positive. Every top entry is positive.
All 13,731,472 integers match, not merely sampled
signs or aggregate totals. The independent
calculation also checks two extra sample points
beyond degree $2b$ in every parity class.
The common SHA-256 of the complete raw stream is
\begin{center}\small
3936a5e2e2bbc942a83548cebd30aff3869529c845e06d8f97505115e9618f0f
\end{center}

Other independent archived diagnostics include:
\begin{center}\small
\begin{tabular}{lr}
\toprule
Diagnostic & Count\\\midrule
Individual tableaux through total size 13 &757,584\\
Insertion fibres through size 10 &52,313\\
Upper-prefix adjacent transports through 7 sites &27,592\\
Thin-word swaps through 8 sites &472,432\\
Thin-word toggles through 8 sites &703,910\\
All nonempty shapes through size 30 &28,628\\
Strict interior tests on these shapes &735,476\\
Thin shapes through 64 with degree shifts &4,001\\
Full independent sampled shapes incl. extra points &292,560\\
\bottomrule
\end{tabular}
\end{center}
These finite checks complement the analytical argument,
rather than establish it by extrapolation.
The independent refinement also has its own exact
finite swap diagnostic as specified in Section 6.

Two failed shortcuts are important.
At $(3,2,1)$ and degree $-2$, the two shifted branching
summands $1+3q^2+q^4$ and $q^{-4}+3q^{-2}+1$ have
twice the product at the central index equal to zero
and the sum of crossed products equal to one.
Thus pairwise nonnegative mixed determinants are not
available as a general induction. For tail $(2,1)$,
base row length 2 and shifted degree 3, the determinant
Newton vector is $(0,13,183,678,1058,750,200)$;
after multiplying the ordinary polynomial by $6!$ its
linear coefficient is $-240$. The certificate uses
nonnegative binomial-basis entries for integer $s\ge0$,
not ordinary-power positivity or an inequality for
continuous $s$.

The original full offline replay compares literal
recursion and symbolic Newton vectors (C++17 with GMP
and Python), using approximately 0.8 GB of transient
raw data. The independent review reproduced the archived
outputs and complete byte streams. A development
enumerator with a trailing zero placeholder failed
at tail size 2 and was fixed before the retained
complete run; no interrupted outputs are used.
The optional decision program's recursion limitation
is noted in Section 5. No numerical or
proof-assistant rerun is performed for this manuscript.
Lean formalization is not claimed.

\section{Prior context and publication scope}
The underlying graded tableau basis and adjacent-exchange
degree relation are prior results~\cite{bkw}; gaplessness
at $e=2$ follows from connectivity and degree steps.
The original thin-shape formulas~\cite{hjo} imply
negative real roots for the normalized thin
tail $P_\mu$; the independent review checked the
normalization and supplied an elementary alternative
word-statistic derivation. This property is used
for the tail only, not assumed for the
extended shape. Stochastic coupling for lattice paths
has related antecedents~\cite{cty}; the required
upper-prefix coupling is derived directly here.
Newton's inequalities and ordinary finite differences
are classical.

The pinned source was the very recent December 24
version 1 preprint. Original and independent audits
record source comparison and limited literature
screens; unavailable citation indexes and incomplete
code searches preclude certification of priority.
No counterexample to the unrestricted Conjecture 2(1)
is identified, but it remains unresolved.
No uniform result for arbitrary tails is claimed.
The mathematical proof and exact computational
certificates are retained privately; a reproducibility
supplement can be considered after review of its
exact contents and release rights.

\paragraph{Author contribution and AI workflow.}
I designed the AI orchestration, including the instructions and verification steps used throughout the research. The mathematical development, computational checks and preparation of this text used AI assistance. Separate automated reviews examined the mathematical arguments and exact evidence. These checks do not constitute human peer review.

\end{document}